\documentclass[11pt]{amsart}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\title[The finite-action conjecture for hydrogen]{A Disproof of the Finite-Action Conjecture\\ in Schrödinger's 1926 Theory of the Hydrogen Continuum}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026}
\thanks{Paper and Lean archive at \url{https://doi.org/10.5281/zenodo.25732921}}
\hypersetup{pdftitle={A Disproof of the Finite-Action Conjecture in Schrödinger’s 1926 Theory of the Hydrogen Continuum},pdfauthor={C. M. Hong}}
\allowdisplaybreaks[2]
\newcommand{\key}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\rd}{\mathrm{d}}
\newcommand{\R}{\mathbb R}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\J}{\mathcal J}

\newcommand{\ang}[2]{\langle #1,#2\rangle}
\newcommand{\ii}{\mathrm i}
\newcommand{\C}{\mathbb C}
\newcommand{\X}{\mathcal X}
\newcommand{\N}{\mathcal N}
\newcommand{\A}{\mathcal A}
\newcommand{\HHH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\Om}{\Omega}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ds}{\dd\sigma}
\newcommand{\dr}{\dd r}

\begin{document}
\begin{abstract}
Can Schrödinger's original variational principle recover the continuous spectrum of hydrogen? In 1926 Schrödinger proposed that variations be required to vanish at infinity. We formulate the finite-action conjecture implicit in this proposal and prove it false at every positive energy. We identify an error on page~370 of his first paper on wave mechanics. The radial derivative of a nonzero positive-energy partial wave has a leading oscillatory term of order $1/r$, whereas Schrödinger estimates it as $O(1/r^2)$. If the action itself must converge over concentric balls, zero is the unique stationary point. If only the change in action must converge, every separated regular wave is stationary. We classify all stationary superpositions and establish an unexpected connection with the arithmetic of polynomial values. The exceptional couplings permitting coincident Coulomb phases form a countable dense set of algebraic numbers, yet at every fixed positive coupling only finitely many pairs of angular momenta coincide. Consequently, every stationary solution under finite change has a finite angular expansion. We extend the analysis beyond the Coulomb potential and establish necessary and sufficient criteria for variational boundary conditions.
\end{abstract}
\maketitle

\part{Hydrogen}
\section{Schrödinger's boundary condition}
Schrödinger seeks real, single-valued, finite and twice continuously differentiable functions that make the integral of his quadratic form over all space an extremum \cite[p.~362]{b1}, in the English version stationary \cite[p.~2]{eng}. A footnote concedes that this formulation is “nicht ganz eindeutig” \cite[p.~362]{b1}. He announces solvability at every positive energy \cite[p.~362]{b1}, \cite[p.~2]{eng}. He adds that his surface condition~(6) will require a further demand on $\delta\psi$ at infinity, “damit auch das oben behauptete kontinuierliche Eigenwertspektrum wirklich existiere” \cite[p.~363]{b1}. The waves he then finds oscillate and decay like $1/r$ \cite[p.~367]{b1}, \cite[p.~5]{eng}. Returning to condition~(6), he proposes “etwa daß $\delta\psi$ im Unendlichen verschwinden, oder wenigstens, daß es einem konstanten Wert zustreben soll” \cite[p.~370]{b1}. The English translation gives the first alternative as “viz. that $\delta\psi$ is to vanish at infinity” \cite[pp.~7--8]{eng}. The second allows a constant limit independent of direction.

We ask whether the first restriction suffices for the unnormalized action. His text leaves open in what sense the integral over all space converges. His nearby \emph{vermuten} on page~370 concerns possible missing eigenvalues. The two conventions below are ours, and the answer depends on which is chosen. His later normalized problem \cite[p.~376]{b1}, \cite[p.~12]{eng} is distinct.

For energy $E>0$ put $k=\sqrt{2mE}/K$ and measure length in units $1/k$. Apart from a positive constant, his functional (3) on a ball becomes
\begin{equation}
 \J_R(f)=\int_{|x|<R}\bigl(|\nabla f|^2-(1+b/r)f^2\bigr)\,\rd x,
 \qquad r=|x|,\quad b=\frac{2me^2}{K^2 k}>0 .
\end{equation}
Take real fields in $\mathcal E=H^1_{\rm loc}(\R^3)\cap C^2(\R^3\setminus\{0\})$, identified almost everywhere. The Coulomb integral on each ball is finite by local $L^6$ control of $f$ and local $L^{3/2}$ integrability of $1/r$. Put
\[
 \mathcal D=\{f\in\mathcal E:\ \J(f)=\lim_{R\to\infty}\J_R(f)\ \text{exists in }\R\}.
\]
The limit is signed. The two terms need not converge separately. The class $\mathcal E$ is larger than Schrödinger's. Read literally, two continuous derivatives at the nucleus exclude the regular $s$- and $p$-waves, as Section~2 shows. A variation $v$ is real, smooth on $\R^3$ and tends uniformly to zero at infinity. At $f\in\mathcal D$ it is admissible if $f+tv\in\mathcal D$ for all sufficiently small real $t$. Stationarity means that $\frac{d}{dt}\J(f+tv)|_{t=0}=0$ for every admissible $v$.

\key{Finite-action conjecture.} \emph{For every $b>0$ there exists a nonzero stationary point in $\mathcal D$ under these variations.} This is the precise assertion we extract from the proposed remedy and its stated purpose. Theorem~\ref{main} disproves it at every positive energy.

\begin{thm}\label{main}
For every $b>0$, zero is the only stationary point in $\mathcal D$. For each nonzero $f\in\mathcal D$ solving
\begin{equation}\label{PDE}
 \Delta f+(1+b/r)f=0\qquad (r>0)
\end{equation}
there is a smooth $v=O(1/r)$, zero near the origin, with $\J(v)$ finite and, for every $t\in\R$,
\[
                 f+tv\in\mathcal D,\qquad\J(f+tv)=\J(f)+2t+t^2\J(v).
\]
\end{thm}
Compactly supported tests give \eqref{PDE} away from zero. Zero is stationary by homogeneity. The conclusion also holds for globally $C^2$ trials, as Schrödinger requires, and under any of the additional requirements of boundedness, decay to zero or $O(1/r)$ decay at infinity. The constructed variations preserve all these properties.

\key{A different convergence convention.} For $f\in\mathcal E$ one can instead require only that $\J_R(f+tv)-\J_R(f)$ have a finite limit for all sufficiently small $t$ and differentiate this limit at zero. Call this \emph{stationarity under finite change} when every such derivative vanishes. Writing $B_R$ for the symmetric polarization of $\J_R$, we have
\[
 \J_R(f+tv)-\J_R(f)=2tB_R(f,v)+t^2\J_R(v).
\]
Adding and subtracting the values at $\pm\tau$, for any one small $\tau>0$, gives convergence of both coefficients, hence of the change for every $t$. The derivative is $2\lim B_R(f,v)$. Including $t=0$ for the original action gives the third coefficient $\J_R(f)$. Thus the conventions agree on $\mathcal D$. Their difference concerns waves outside $\mathcal D$.

Theorem~\ref{change} classifies the stationary points under finite change. They are the solutions whose active phases all agree, and each has only finitely many active degrees. Schrödinger's separated waves are among them. His remedy therefore fails under the first convention and succeeds for every separated wave under the second.

Part~1 concerns hydrogen. Section~2 identifies the derivative error and examines both remedies. Section~3 treats finite action and finite change and counts phase coincidences. Section~4 shows that only finitely many pairs of degrees align at each coupling, which completes both theorems. Section~5 exhibits zero-action waves. Part~2 asks which of these phenomena survive for general potentials under a trace hypothesis. Sections~6--12 classify boundary data, and Sections~13--14 test whether finite action depends on the centre of the balls. Section~15 discusses scope and verification. Appendix~A gives a second, purely analytic proof of the infinite case. The results leave the hydrogen spectrum unchanged.

\section{The radial derivative error on page 370}
For a real spherical harmonic $Y$ of unit norm and degree $\ell$, set $u=r\ang{f(r,\cdot)}Y$, with inner product on the unit sphere. Write $\lambda_\ell=\ell(\ell+1)$. Separation gives
\begin{equation}\label{rad}
 u''+Q_\ell u=0,\qquad Q_\ell=1+b/r-\lambda_\ell/r^2 .
\end{equation}
Let $F_\ell(r)=F_\ell(-b/2,r)$ denote the standard regular Coulomb solution \cite[{\S\S33.2, 33.5, 33.11}]{b6}. Near zero the regular branch has the expansion
\[
 F_\ell/r=c_\ell r^\ell\left(1-\frac{br}{2(\ell+1)}+O_\ell(r^2)\right),\qquad c_\ell\ne0 .
\]
The linear coefficient follows by substitution into \eqref{rad}. The other branch gives a field asymptotic to a nonzero multiple of $r^{-\ell-1}$ in the projection, which violates local $L^6$ integrability. The regular $s$-wave has a cusp. For a $p$-wave the second term is a nonzero multiple of $|x|$ times a linear form, which fails to be $C^2$ at zero. Equivalently, the Taylor expansion of a globally $C^2$ field has no linear term in its spherical mean and no quadratic term in any degree-one projection. The class $\mathcal E$ allows both waves.

 For each fixed $\ell$,
\begin{align}
 F_\ell&=\sin(\theta+\delta_\ell)+O_\ell(r^{-1}),&
 F_\ell'&=\cos(\theta+\delta_\ell)+O_\ell(r^{-1}),\label{asym}\\
 \theta&=r+\tfrac b2\log(2r),&
 \delta_\ell&=\arg\Gamma(\ell+1-\ii b/2)-\ell\pi/2 .\nonumber
\end{align}

\key{Schrödinger's estimate and the correction.} In the last paragraph of \cite[p.~370]{b1}, reproduced in \cite[p.~7]{eng}, Schrödinger infers from the $1/r$ decay of $\psi$ that $\partial_r\psi$ decays as $1/r^2$. For a nonzero angular projection $f_Y(r)=\langle f(r,\cdot),Y\rangle=aF_\ell(r)/r$, the product rule and the two estimates in \eqref{asym} give
\begin{equation}
\boxed{\displaystyle
 f_Y'(r)=\frac{aF_\ell'(r)}r-\frac{aF_\ell(r)}{r^2}
        =\frac{a\cos(\theta(r)+\delta_\ell)}r+O_\ell(r^{-2}).}
\label{correction}
\end{equation}
Only the second term in the product rule has the claimed decay. At radii with $\theta(r)+\delta_\ell=2\pi n$, $r f_Y'(r)\to a\ne0$. Thus $f_Y'$ cannot be $O(r^{-2})$. The estimate on page~370 therefore fails even for one nonzero mode.

\key{An independent check using only the wave amplitude.} Orient $Y$ so $a>0$. Take arbitrarily large $x$ with $\sin(\theta(x)+\delta_\ell)=1$ and the following trough $y$. Since $\theta'\ge1$, $0<y-x\le\pi$. If $r f_Y(r)=a\sin(\theta+\delta_\ell)+o(1)$ then $f_Y(x)>a/(2x)$ and $f_Y(y)<0$ for large $x$. By the mean value theorem some $z\in(x,y)$ satisfies $z|f_Y'(z)|>a/(2\pi)$. This excludes even $f_Y'=o(1/r)$ without differentiating an asymptotic remainder.

For a solution the polarized integral equals the boundary pairing
\begin{equation}\label{B}
 B_R(f,v)=\int_{|x|=R} v\,\partial_r f\,\rd S
 =\int_{|x|<R}\bigl(\nabla f\cdot\nabla v-(1+b/r)fv\bigr)\,\rd x .
\end{equation}
To justify this at the nucleus, cut a smooth test off on $|x|\le\epsilon$ and restore it for $|x|\ge2\epsilon$. The cutoff gradient has $L^2$ norm $O(\sqrt\epsilon)$, so its pairing with $\nabla f$ tends to zero. This extends the equation weakly across zero. The local bilinear form is continuous on $H^1$ by the same Hölder estimate used in Section~1. Density therefore permits testing with an $H^1$ function times a compact cutoff. Letting the outer cutoff decrease to the ball indicator gives \eqref{B} by smoothness near the outer sphere, including for $v=f$. In particular $\J_R(f)=B_R(f,f)$.

\begin{prop}\label{short}
If $B_R(f,v)\to0$ for every smooth $v$ vanishing at infinity, then a solution $f$ is zero. It suffices to test the countable family $v=\chi(r)Y/r$ for harmonics in a real orthonormal basis, where $\chi$ is smooth, zero near zero and one for large $r$.
\end{prop}
\begin{proof}
For a nonzero projection, \eqref{correction} gives
\[
 B_R(f,v)=u'(R)-u(R)/R=a\cos(\theta(R)+\delta_\ell)+O_\ell(R^{-1}).
\]
The increasing phase crosses all sufficiently large multiples of $\pi$. The pairing has subsequential limits $a$ and $-a$. Completeness of the harmonics finishes the proof.
\end{proof}
For a finite expansion, uniform $o(1/r)$ decay of $v$ suffices since $\partial_r f=O(1/r)$. The weaker condition $v=O(1/r)$ fails.

\key{The constant-limit alternative.} Schrödinger states that for a constant limit the spherical harmonics make the surface integral vanish \cite[p.~370]{b1}, \cite[p.~8]{eng}. The harmonic of degree zero is itself constant, and there the statement fails. For a pure $s$-wave take $Y_0=(4\pi)^{-1/2}$ and $v=c\chi$ with $c\ne0$. Then
\[
 B_R(f,v)=c\sqrt{4\pi}\,aR\cos(\theta(R)+\delta_0)+O(1).
\]
This grows in magnitude along a sequence. Even an $O(R^{-2})$ derivative bound alone would give only $O(1)$. An exactly constant tail cancels against positive degrees by orthogonality, but convergence to a constant still allows the oscillating boundary pairing of Proposition~\ref{short} by adding its test to the constant. These statements concern the surface condition alone. The constant test here has divergent self-action.

\subsection*{Why the stronger theorem needs another argument}
The test in Proposition \ref{short} has $\J_R(v)=-R+O(\log R)$. Requiring finite action can therefore exclude it. For a single mode $\J_R(f)$ itself oscillates. With several modes those oscillations can cancel. We must prove both that enough independent phases remain in a finite-action solution and that one can test them without leaving the domain.

The factor $R^2$ from surface area compensates the two factors of $1/R$ in the test and the radial derivative. Formula \eqref{correction} uses the separate derivative expansion \cite[eqs.~33.11.2--33.11.6]{b6}.

\subsection*{Deriving the two estimates from the radial equation}
The correction above does not require the explicit gamma function phase. We give a direct argument for both error bounds with a phase determined by the solution. Let $u$ be any nonzero real solution of \eqref{rad} on $(0,\infty)$. Put
\[
 h=\theta'=1+b/(2r),\quad K_0=\lambda_\ell+b^2/4,\quad
 W=hu,\quad E_0=(u')^2+W^2 .
\]
Since $b>0$, $h>1$ and $|u|\le|W|$. The equation gives $u''=-hW+K_0u/r^2$ and $W'=hu'-bu/(2r^2)$. Hence
\[
 E_0'=\frac{2K_0u'u-bWu}{r^2},\qquad
 |E_0'|\le\frac{K_0+b}{r^2}E_0 .
\]
Choose $R>0$ with $u(R)\ne0$. For $r\ge R$, multiplication by the two integrating factors $\exp(\pm(K_0+b)/r)$ gives
\[
 0<E_0(R)e^{-(K_0+b)/R}\le E_0(r)\le E_0(R)e^{(K_0+b)/R}.
\]
Write $Z=e^{-\ii\theta}(u'+\ii W)$. Direct differentiation yields
\[
 Z'=e^{-\ii\theta}(K_0-\ii b/2)u/r^2 .
\]
Thus $Z$ has a limit $a e^{\ii\delta}$ with $a>0$, since $|Z|^2=E_0$. Each real component differs from its limit by at most $(K_0+b/2)\sup_{t\ge R}|u(t)|/r$. Indeed, if $|g'|\le C/r^2$, the intervals $[g(r)-C/r,g(r)+C/r]$ are nested and shrink to a point. Undoing the rotation and using $h-1=b/(2r)$ proves
\[
 u=a\sin(\theta+\delta)+O(r^{-1}),\qquad
 u'=a\cos(\theta+\delta)+O(r^{-1}).
\]
This argument applies to either radial branch on the tail. The proof below needs only phase differences modulo $\pi$ and can obtain them without the gamma function.

\section{Finite action, finite change and phase coincidences}
Combine all components of a given degree into one normalized real harmonic $Y_\ell$. With active degrees $S$ and positive coefficients $a_\ell$, write
\[
 r f(r,\omega)=\sum_{\ell\in S}a_\ell F_\ell(r)Y_\ell(\omega).
\]
There is just one regular radial solution per degree. All angular projections below involve only finitely many harmonics. For infinite sums we use Parseval on compact radial intervals away from zero.
\begin{lem}\label{pair}
If two active degrees have phases distinct modulo $\pi$, there is a smooth $v=O(1/r)$ vanishing near zero with $\J(v)$ finite and $B_R(f,v)\to1$. If $\J(f)$ exists this gives the direction of Theorem~\ref{main}.
\end{lem}
\begin{proof}
Let the two degrees be $j,h$. Define
\[
 P=\sum_{\ell=j,h}a_\ell\cos\delta_\ell\,Y_\ell,\qquad
 Q=-\sum_{\ell=j,h}a_\ell\sin\delta_\ell\,Y_\ell .
\]
The projection of $r\partial_r f$ onto their span is $P\cos\theta+Q\sin\theta+O(1/r)$. The two vectors are independent by the sine of the phase difference. Choose their dual vectors $A_0,C_0$ in that plane, so that the matrix of pairings of $(P,Q)$ with $(A_0,C_0)$ is the identity.

Take two orthonormal harmonic directions perpendicular to every active $Y_\ell$. Degree one alone has dimension three and uses at most one direction. In the two original and two additional coordinates, if $A_0=(a,b_0)$ and $C_0=(c,d_0)$, set
\[
 A=(a,b_0,c,d_0),\qquad C=(c,d_0,-a,-b_0).
\]
They are orthogonal with equal norm $d$ and the original pairings are unchanged.

Put $V=A\cos\theta+C\sin\theta$ and $v=\chi V/r$. The boundary pairing tends to $\cos^2\theta+\sin^2\theta=1$, up to an error tending to zero. On the tail, $\|V\|^2=d^2$, $\ang{V}{V'}=0$, and $\|V'\|^2=d^2(\theta')^2$. Consequently
\begin{align*}
 \frac{\rd}{\rd r}\J_r(v)
 &=\|V'-V/r\|^2-(1+b/r)\|V\|^2+r^{-2}\|\nabla_{\sph}V\|^2\\
 &=r^{-2}\big[(1+b^2/4)d^2+\|\nabla_{\sph}V\|^2\big].
\end{align*}
This is integrable in $r$. Thus the change in action converges for all $t$. If the original action also converges, adding it gives the claimed variation line.
\end{proof}
\subsection*{The finite expansion case}
Write $w_\ell=a_\ell^2$. By \eqref{asym}, for a finite sum
\begin{equation}\label{finite}
 \J_R(f)=\tfrac12\operatorname{Im}\!\left(e^{2\ii\theta(R)}
 \sum_{\ell\in S} w_\ell e^{2\ii\delta_\ell}\right)+O_f(R^{-1}).
\end{equation}
Convergence is equivalent to the complex sum being zero. Its coefficients are positive, so the phases cannot all agree modulo $\pi$. Lemma \ref{pair} proves the finite case.

\subsection*{Stationarity under finite change}
\begin{thm}[Phase criterion]\label{change}
Let $f\in\mathcal E$ be a nonzero solution of \eqref{PDE}. Under finite change it is stationary exactly when all its active phases agree modulo $\pi$. In that case only finitely many degrees are active.
\end{thm}
\begin{proof}
If two active phases differ modulo $\pi$, Lemma~\ref{pair} gives a variation with nonzero derivative. If all agree, Theorem~\ref{align} below shows that the expansion is finite. Fix $m\in S$ and choose $R_n\to\infty$ with $\cos(\theta(R_n)+\delta_m)=0$. All active cosines vanish there, so \eqref{asym} gives $\|R_n\partial_r f\|_2=O(1/R_n)$. Hence
\[
 |B_{R_n}(f,v)|\le R_n\|R_n\partial_r f\|_2\|v(R_n,\cdot)\|_2=o(1).
\]
Admissibility gives the full limit, which must therefore vanish.
\end{proof}
In particular every single partial wave is stationary under finite change, although its action oscillates by \eqref{finite}. For a single degree the argument that a convergent pairing must vanish does not even require decay of $v$. The pairing is the projection of $Rv$ times the continuous factor $a_\ell(F_\ell'-F_\ell/R)$, which has arbitrarily large zeros by \eqref{asym}, so any finite limit is zero. An aligned solution never has finite action, again by \eqref{finite}.

\subsection*{How often do phases coincide?}
For each $n\ge1$ the gamma recurrence gives
\[
 \delta_n-\delta_{n-1}\equiv-\pi/2-\arctan(b/(2n))\pmod\pi.
\]
There is also a direct radial proof. Put $a=b/(2n)$, $s=n/r-a$, $u=F_{n-1}$ and $v=su-u'$. Then $v'=(1+a^2)u-sv$ and $v''+Q_nv=0$. Initially $v=O(1)$, so $(r^nv)'=r^n((1+a^2)u+av)=O(r^n)$ implies $v=O(r)$ and then $v'=O(1)$. Its Wronskian with $F_n$ is constant and vanishes at zero. At infinity $v$ has leading term $-a\sin(\theta+\delta_{n-1})-\cos(\theta+\delta_{n-1})$, giving the stated phase shift.

\begin{prop}[Exceptional couplings]\label{exceptions}
For $0\le j<h$ put $d=h-j$. Exactly $\lfloor(d-1)/2\rfloor$ distinct $b>0$ give $\delta_h\equiv\delta_j\pmod\pi$. Their union over all pairs is a countable dense set of algebraic numbers in $(0,\infty)$, even restricting to $j\ge2$.
\end{prop}
\begin{proof}
The condition is
\[
  d\pi/2+S_{jh}(b)\in\pi\mathbb Z,\qquad
  S_{jh}(b)=\sum_{n=j+1}^h\arctan\frac b{2n}.
\]
The sum increases strictly from zero to $d\pi/2$. Counting multiples of $\pi$ strictly between $d\pi/2$ and $d\pi$ gives the formula. The exceptional values are zeros of the imaginary part of $(-\ii)^d\prod_{n=j+1}^h(2n-\ii b)$, a nonzero integer polynomial by strict phase variation. The union is countable.

Given $b_*>0$, choose $h_j$ with $h_j-j$ odd and $h_j/j\to\exp(\pi/b_*)$. For fixed $b>0$ the Taylor remainder for the arctangent gives
\[
 S_{j h_j}(b)=\frac b2\sum_{n=j+1}^{h_j}\frac1n+O_b(j^{-2})
                  \longrightarrow\frac{\pi b}{2b_*}.
\]
For large $j$ the unique root of $S_{j h_j}(b)=\pi/2$ is an alignment. Evaluating at $b_*\pm\epsilon$, $0<\epsilon<b_*$, traps the root between them for all sufficiently large $j$.
\end{proof}
For $h=j+3$ the real part of $\prod_{n=j+1}^{j+3}(n-\ii b/2)$ is $(j+2)((j+1)(j+3)-3b^2/4)$. Thus degrees $0,3$ align at $b=2$, and $2,5$ at $b=2\sqrt5$. The latter pair gives a globally $C^2$ example stationary under finite change.

Since $b$ is proportional to $E^{-1/2}$, the exceptional energies are also countable and dense.

\section{Finitely many phase coincidences at each coupling}
Proposition~\ref{exceptions} fixes the two degrees and varies the coupling. We now allow both degrees to vary at a fixed coupling.

\begin{thm}[Finite alignment]\label{align}
For each $b>0$ the set
\[
 \{(j,h)\in\mathbb Z_{\ge0}^2:\ j<h,\quad \delta_h\equiv\delta_j\pmod\pi\}
\]
is finite. In particular, above a threshold depending on $b$, the phase of each degree differs modulo $\pi$ from that of every other degree.
\end{thm}
\begin{proof}
If there is a coincidence, $b$ is algebraic by Proposition~\ref{exceptions}. Put $\gamma=\ii b/2$ and let $g\in\mathbb Z[X]$ be the primitive minimal polynomial of $\gamma$ with positive leading coefficient. Its degree $D$ is at least two since $\gamma$ is nonreal. The recurrence of Section~3 gives
\begin{equation}\label{unit}
 e^{2\ii(\delta_h-\delta_j)}
 =\prod_{m=j+1}^h\frac{\gamma-m}{\gamma+m}.
\end{equation}
For an aligned pair the two products obtained by clearing denominators agree. Thus $\gamma$ is a root of the integer polynomial
\[
 P_{jh}(X)=\prod_{m=j+1}^h(X-m)-\prod_{m=j+1}^h(X+m).
\]
Gauss's lemma gives $g\mid P_{jh}$ in $\mathbb Z[X]$. Evaluate at any integer $j<n\le h$. The first product vanishes, so
\begin{equation}\label{smooth}
             g(n)\ \bigm|\ \prod_{m=j+1}^h(n+m).
\end{equation}
In particular every prime divisor of every such $g(n)$ is at most $2h$.

\key{A fixed lower degree.} For fixed $j$, Nagell's theorem \cite[p.~344]{nagell} gives a prime factor exceeding $2h$ in $\prod_{n=1}^h g(n)$ for every sufficiently large $h$. It cannot come from the finitely many nonzero values through $j$. This contradicts \eqref{smooth}. See also \cite[p.~379]{erdos}.

\key{Both degrees variable.} To control the moving interval, put $L(0)=0$ and
\[
 Q(N)=\prod_{n=1}^N |g(n)|,\qquad
 L(N)=\sum_{p>2N} v_p(Q(N))\log p ,
\]
where $p$ ranges over primes and $v_p$ counts multiplicity. By \eqref{smooth},
\begin{equation}\label{decrease}
           L(h)=\sum_{p>2h}v_p(Q(j))\log p\le L(j).
\end{equation}
For this fixed irreducible polynomial, Sah's Propositions~2.1 and~3.1 \cite[pp.~894--895]{sah} give
\[
 \sum_{p\le N}v_p(Q(N))\log p\sim N\log N,\qquad
 \sum_{N<p\le 2N}v_p(Q(N))\log p=O_g(N).
\]
The second sum is bounded by the corresponding sum up to any larger fixed multiple used there. Since $\log Q(N)=DN\log N+O_g(N)$ by Stirling's formula,
\[
                     L(N)\sim(D-1)N\log N .
\]
But alignment with $j\ge1$ implies
\[
 \frac\pi2\le\sum_{n=j+1}^h\arctan\frac b{2n}
             \le\frac b2\log(h/j).
\]
Indeed the sum is a positive multiple of $\pi/2$. Thus $j/h\le e^{-\pi/b}<1$. If there were infinitely many aligned pairs, we could choose a sequence with $h\to\infty$ and necessarily $j\to\infty$ by \eqref{decrease}, since $L(h)\to\infty$. Along this sequence
\[
        1\le\frac{L(j)}{L(h)}
        =(1+o(1))\,\frac{j\log j}{h\log h}
        \le (1+o(1))e^{-\pi/b},
\]
a contradiction.
\end{proof}

At $b=2\sqrt5$ two different pairs occur. Section~3 gives $(2,5)$, and $\prod_{m=1}^4(m-\ii\sqrt5)=-126$ gives $(0,4)$ by \eqref{unit}. Thus the theorem allows several coincidences at one coupling.

For $b=2$ and $j=0$, alignment forces $\prod_{n\le h}(n^2+1)$ to be a square, since $\prod_{n\le h}(n-\ii)$ is then real or purely imaginary. Cilleruelo proved that this happens only for $h=3$ \cite{cilleruelo}. Hence degree three is the only one aligned with degree zero at $b=2$.

\key{Completion of the proof of Theorem~\ref{main}.} Let $f\in\mathcal D$ be a nonzero solution of \eqref{PDE}. If all its active phases agreed modulo $\pi$, Theorem~\ref{align} would make the expansion finite and \eqref{finite} would make the action oscillate. So two active phases differ modulo $\pi$, and Lemma~\ref{pair} supplies the required variation. \hfill$\square$

The arithmetic enters only to exclude an infinite aligned set. Appendix~A excludes it for finite-action solutions by analysis of the radial equation alone.

\section{Nonzero Coulomb solutions with zero limiting action}
\begin{prop}
For each $b>0$ there is a real nonzero $C^2$ solution of \eqref{PDE} with just three active degrees, $f=O(1/r)$ and $\J(f)=0$.
\end{prop}
\begin{proof}
For even degrees the angles $2\delta_\ell$ modulo $2\pi$ have a lift whose successive increments are
\[
 -2\left(\arctan\frac{b}{2(\ell+1)}+
          \arctan\frac{b}{2(\ell+2)}\right).
\]
They tend to zero and their sum diverges to $-\infty$. Crossing successive translates of any prescribed angle therefore gives arbitrarily close approximations to that angle. Choose three even degrees at least two whose doubled phases lie close enough to $0,2\pi/3,4\pi/3$ that their triangle strictly contains the origin. Its positive barycentric coordinates give weights $w_\ell$ summing to one and satisfying $\sum w_\ell e^{2\ii\delta_\ell}=0$. Use coefficients $\sqrt{w_\ell}$ in Section 3. Regularity holds because $F_\ell Y_\ell/r$ near zero is a homogeneous harmonic polynomial of degree $\ell$ times an analytic function of $r$. For $\ell\ge2$ the correction after the constant factor has derivatives of orders $j\le2$ of size $O(r^{\ell+1-j})$. Formula \eqref{finite} now gives the claim.
\end{proof}

\subsection*{An example with rational weights}
Take $b=2$ and use degrees $2,3,4$ with weights $(40,77,51)/168$. Relative to degree two the three doubled phase factors are
\[
 1,\qquad -\frac45+\frac35\ii,\qquad \frac{36}{85}-\frac{77}{85}\ii .
\]
The weighted sum is exactly zero. Thus $f=r^{-1}\sum\sqrt{w_\ell}F_\ell Y_\ell$ has zero limiting action. In this example a perturbation is given by
\[
 v(r,\omega)=\frac{2\chi(r)}r\sum_{\ell=2}^4
 \sqrt{w_\ell}\cos(\theta(r)+\delta_\ell)Y_\ell(\omega).
\]
The weighted cosine and sine squares both sum to $1/2$, and the mixed sum vanishes. Hence on the tail $\|rv\|^2=2$ and $\|\partial_r(rv)\|^2=2(\theta')^2$, so $\J(v)$ exists as in Section 3. By \eqref{B}, $B_R(f,v)$ tends to one. The first variation is exactly two.

The value two reflects our normalization of $v$. The obstruction is that the derivative is nonzero. For the same $f$ the first variation vanishes against every compactly supported test by \eqref{B}. This example separates the local equation from the boundary condition at infinity.

\part{General potentials}
\section{Scattering data for a wider class of potentials}
The weights in \eqref{finite} test convergence, while Lemma~\ref{pair} detects a nonzero first variation. We now separate those two questions for a wider class of potentials. We assume a strong spherical trace, which lets us prescribe the leading boundary data and vary them independently of the equation in the interior. For a real function $f$ on $\R^d$, $d\ge2$, write
\[
 \LL f=\Delta f+Qf,\qquad
 J_R(f)=\int_{|x|<R} (|\nabla f|^2-Qf^2)\dd x .
\]
We distinguish convergence of $J_R$ from stationarity of its limit $J$ and from solvability for prescribed boundary data. In the Coulomb case $d=3$ and $Q=1+b/r$, this is precisely the functional of Theorem~\ref{main}.
Put $s=(d-1)/2$, $S=\mathbb S^{d-1}$ and $\HHH=L^2(S,d\sigma;\C)$, with surface measure $\sigma$. For large $r$ suppose
\begin{equation}\label{geq1}
 Q(r,\omega)=p(r)^2+2p(r)\beta(\omega)/r+W(r,\omega),
 \qquad \int^\infty\|W(r,\cdot)\|_\infty\dr<\infty.                 
\end{equation}
The coefficient $Q$ represents $k^2$ minus the potential in scaled units. Here $p$ is real $C^1$, $p\to k>0$, $p'\in L^1$ on the tail and $\beta$ is real $C^2(S)$. Take $Q$ real and locally integrable, locally bounded away from the origin. This includes short-range angular perturbations, attractive or repulsive Coulomb terms and slower radial tails such as $p^2=k^2+c r^{-\gamma}$, $\gamma>0$. Set
\[
 \theta=\phi(r)+\beta(\omega)\log r,\qquad \phi'=p,\qquad h=\partial_r\theta .
\]
Choose a fixed integration constant. For the local part of $\X$ take real $H^1_{\rm loc}$ fields, $C^2$ off the origin, locally bounded, and with classical Laplacian integrable on punctured balls up to zero. These hypotheses accommodate Coulomb cusps and keep all local products with $Q$ integrable. Green's formula across zero follows by the cutoff of Section~2. Its extra term is bounded by
\[
 C\|v\|_{L^\infty(B_{2\epsilon})}\,
 \|\nabla f\|_{L^2(B_{2\epsilon})}\epsilon^{(d-2)/2}=o(1)
\]
even for $d=2$. For Coulomb solutions in $\mathcal E$, local boundedness also follows from interior elliptic regularity. Indeed $1/r\in L^{5/2}_{\rm loc}$ and $f\in L^6_{\rm loc}$ give $\Delta f\in L^{30/17}_{\rm loc}$, so $f\in W^{2,30/17}_{\rm loc}\subset C^0$ locally.

Put $u=r^sf$ and $F=r^s\LL f$. On the tail require $F\in L^1(\dr;L^2(S))$ and
\begin{equation}\label{geq2}
 u=\im(e^{\ii\theta}z)+o_{L^2}(1),\qquad
 u'=h\re(e^{\ii\theta}z)+o_{L^2}(1).                            
\end{equation}
Primes denote radial derivatives. The trace $z=\Tr f$ is unique by taking the limit of $e^{-\ii\theta}(u'/h+\ii u)$. A scattering state here means $\LL f=0$ distributionally with $z\ne0$. Compact tests are in $\X$. These strong limits are a restriction relative to theories with averaged remainders \cite{b3}.

\begin{lem}\label{general1}Every $z\in\HHH$ occurs as a trial trace, even with a representative tending uniformly to zero at infinity. If $F$ is integrable as above, a sufficient condition for \eqref{geq2} is $\int^\infty r^{-2}\|\Delta_Su\|_2\dr<\infty$.
\end{lem}
\begin{proof}
The reduced equation is
\[
 u''+h^2u=F-r^{-2}\Delta_Su+
 \big[(s(s-1)+\beta^2)/r^2-W\big]u .
\]
For $Z=e^{-\ii\theta}(u'/h+\ii u)$ one has $Z'=e^{-\ii\theta}[(u''+h^2u)/h-h'u'/h^2]$. Since $h$ is bounded above and away from zero on a tail, $\|Z'\|_2\le a+b\|Z\|_2$ with $a,b\in L^1$ under the stated condition. Gronwall's inequality gives boundedness and then convergence.

For surjectivity approximate $z$ by smooth $z_j$ within $2^{-j}$ in $L^2$. Interpolate from $z_j$ to $z_{j+1}$ on $[R_j,2R_j]$ with a fixed smooth step in $r/R_j$, holding the latter value up to $R_{j+1}>2R_j$. The resulting $a(r)$ has $a',a''$ integrable in $L^2(S)$ norm and $a'\to0$. Choose $R_j$ so large that
\[
 \big(1+\|z_j\|_{C^2}+\|z_{j+1}\|_{C^2}\big)
 \left[R_j^{-s}+\int_{R_j}^\infty (1+\log^2 r)r^{-2}\dr\right]<2^{-j}.
\]
Set $u=\im(e^{\ii\theta}a)$ and cut off near the origin. These bounds give uniform decay of $f$, integrability of $r^{-2}\Delta_Su$ and, by differentiation in the reduced equation, the required integrability of $F$. Equation \eqref{geq2} follows directly.
\end{proof}

\section{The exact test at an individual wave}
For $z,w\in\HHH$ use the bilinear oscillatory integral and the real skew form
\[
 B_t(z,w)=\int_S e^{2\ii t\beta}zw\ds,\qquad
 \Om(z,w)=\im\int_S\bar z w\ds.
\]
Write $z\perp_\beta w$ when $B_t(z,w)\to0$ as $t\to+\infty$, and $\N=\{z:z\perp_\beta z\}$. Define the surface-subtracted action
\begin{equation}\label{geq3}
 \A(f)=\lim_{R\to\infty}\left(J_R(f)-\int_{|x|=R} f\,\partial_r f\dd S_x\right)
      =-\int_{\R^d} f\LL f\dd x.                                
\end{equation}
The last integral converges absolutely by the residual condition and boundedness of $\|u\|_2$ on the tail. The identity is Green's formula.

\begin{thm}[Boundary criterion]\label{general2}
On $\X$, $J(f)$ exists exactly for $z=\Tr f\in\N$ and then equals $\A(f)$. Let $M\subset\HHH$ be any allowed set of traces. Define
\[
 D_z=\{w:z+\tau w\in M\text{ for all sufficiently small real }\tau,\
             z\perp_\beta w,\ w\perp_\beta w\}.
\]
For the ordinary action with admissible straight lines, the complete set of stationary scattering traces is
\begin{equation}\label{geq4}
 \boxed{\ \{z\in\Lambda\cap M\cap\N:\ z\ne0,\quad
                      \Om(z,w)=0\ \text{for every }w\in D_z\}\ }, 
\end{equation}
where $\Lambda=\Tr(\ker\LL\cap\X)$. For $\A$ drop all $\perp_\beta$ and $\N$ requirements. For unrestricted traces neither action has a stationary scattering state.
\end{thm}
\begin{proof}
By \eqref{geq2} the surface term in \eqref{geq3} is
\[
 \int_S u(u'-su/R)\ds
 =\tfrac{k}{2}\im\{e^{2\ii\phi(R)}B_{\log R}(z,z)\}+o(1).
\]
The factor $B_{\log R}$ changes by $o(1)$ under any fixed bounded shift in $R$, since $\beta$ is bounded. Shifts by $\pi/(2k)$ and $\pi/(4k)$ reverse the sign and rotate by $\ii$, respectively, up to $o(1)$. Thus existence of a limit forces it to be zero and forces both quadratures to vanish. Conversely $z\in\N$ suffices. Expanding at $0,\pm\tau$ proves the two tests defining admissible directions at such $z$.

Compact variations force $\LL f=0$. At a solution, Green's identity gives, for $\Tr v=w$,
\begin{equation}\label{geq5}
 \A'(f)v=-\int f\LL v\dd x
 =\lim_{R\to\infty}\int_{|x|=R}(v\partial_r f-f\partial_r v)\dd S_x
 =k\Om(z,w).                                                     
\end{equation}
All allowed $w$ lift by Lemma~\ref{general1}. For unrestricted data $w=\ii z$ is admissible at every allowed $z$ and gives $k\|z\|_2^2$.
\end{proof}
\key{Decay alone.} In particular the obstructing variation can tend uniformly to zero. At the opposite extreme, imposing $\|r^sv\|_2=o(1)$ forces $w=0$ by \eqref{geq2} at radii separated by $\pi/(2k)$. Such variations preserve stationarity of every solution already in the action domain.

\key{Finite change for general traces.} If only the change of $J_R$ must converge, the same criterion \eqref{geq4} holds with $z\in\N$ omitted and $D_z$ unchanged. Indeed the oscillating part of the difference has coefficient
\[
       2\tau B_{\log R}(z,w)+\tau^2 B_{\log R}(w,w).
\]
The same two shifts and the values $\pm\tau$ force both coefficients to vanish in the limit. Conversely these two limits suffice. The limiting change then equals the change of $\A$, so \eqref{geq5} still gives the derivative.

For example, with a common phase and unrestricted traces this gives a simple classification even in the full trace space. A nonzero solution is stationary under finite change exactly when $z=e^{\ii\delta}a$ with $a$ real. For such $z$, $\int zw\ds=0$ implies $\Om(z,w)=0$. Conversely write $z=a+\ii b$ with $a,b$ independent over $\R$. Choose real dual vectors $c,d$ in their span with $\langle a,c\rangle=\langle b,d\rangle=1$ and the cross pairings zero. Then $w_0=d-\ii c$ gives $\int zw_0\ds=0$ and $\Om(z,w_0)=-2$. Choose a real unit vector $e$ orthogonal to both $a,b$ and set
\[
       w=w_0+\gamma e,\qquad \gamma^2=-\int w_0^2\ds.
\]
Now $\int w^2\ds=0$ with the other pairings unchanged. This proves the classification for variations in $\X$, which have prescribed strong asymptotics. It is the counterpart of Theorem~\ref{change}, which for the Coulomb potential allows all smooth uniformly vanishing tests with finite change and shows in addition that $a$ is a finite sum of harmonics.

\section{When a whole boundary prescription works}
We call a boundary family \emph{compatible} if the action exists throughout its trial class and the boundary part of its first variation vanishes there. Then stationarity is equivalent to the field equation with the prescribed traces. This requirement is stronger than asking for a particular solution to be stationary.

All trace submanifolds are real Hilbert submanifolds of $\HHH$. For $C^1$ curves use the topology of local $H^1$ and $L^\infty$ convergence, local $L^1$ convergence of the Laplacian, $C^2$ convergence on compact sets away from zero, uniform $L^2(S)$ control of $u,u'$ on the tail and $L^1_rL^2_\omega$ control of $F$ there, starting at a fixed large radius. The trace is continuous and \eqref{geq3} is a continuous quadratic form. Every $C^1$ trace curve on a compact parameter interval lifts to a $C^1$ field curve. Indeed in Lemma~\ref{general1} take successive finite spherical projections approximating the curve and its parameter derivative uniformly within $2^{-j}$ by compactness. Enlarge $R_j$ to cover both sets of $C^2(S)$ norms. The same summable bounds justify differentiation in the stated topology, by truncating tails of the residual and the amplitude differences. A constant zero-trace adjustment fixes the starting field.

Let $z=\Tr f\in M$ and $w=\Tr v\in T_zM$. Along any $C^1$ trial curve through $f$ with velocity $v$ and traces in $M$, Green’s formula gives
\[
 (\A+C\circ\Tr)'(f)v=-2\int v\LL f\dd x+k\Om(z,w)+dC_z(w).
\]
Here $C$ is any differentiable scalar boundary term on a smooth trace manifold $M$. For $J$ restrict to $M\subset\N$. Thus for curve variations at an individual point use velocities of curves in $M\cap\N$ in \eqref{geq4}. These can differ from straight-line directions.

\begin{thm}[Compatibility and solvability]\label{general3}
For $\A$, a smooth trace manifold $M$ is compatible without an added term exactly when $\Om(z,T_zM)=0$ everywhere. A scalar correction exists exactly when the one-form $\alpha_z(w)=k\Om(z,w)$ on $M$ is exact. For $J$ both statements require in addition $M\subset\N$.

For $M=g+L$ with $L$ a closed real subspace, a correction exists for $\A$ exactly when $\Om(L,L)=0$. One may take $C(z)=-k\Om(g,z)$. Without a correction one also needs $\Om(g,L)=0$. For $J$ impose in addition
\[
  g\perp_\beta g,\quad g\perp_\beta L,\quad L\perp_\beta L .
\]
For either compatible problem there is a scattering state precisely when $(g+L)\cap\Lambda$ contains a nonzero element. Independently of compatibility, every coset meets the solution trace space exactly once if and only if $\HHH=\Lambda\oplus L$ as real spaces.
\end{thm}
\begin{proof}
The variation formula and curve lifting give the first claims. Since $d\alpha(v,w)=2k\Om(v,w)$, cancellation requires isotropic tangent spaces. On an affine space the displayed correction then works. Expanding $B_t$ and polarizing gives the three additional conditions. Finally a coset meets $\Lambda$ exactly for $g\in\Lambda+L$ and any intersection is a translate of $\Lambda\cap L$.
\end{proof}
Uniqueness of a field further requires injectivity of the trace on solutions. For closed complementary spaces the trace projection is bounded. Green's formula makes $\Lambda$ isotropic, with no assumption of maximality.

\section{How to use the test}
For a common radial phase take $\beta=0$, absorbing any constant logarithmic phase into $\phi$. Then $\N$ is the complex null cone for $B(z,w)=\int zw\ds$. In particular, writing $z=a+\ii b$ with $a,b$ real gives
\[
 J(f)\ \text{exists}\quad\Longleftrightarrow\quad
             \|a\|_2=\|b\|_2,\quad \langle a,b\rangle=0.
\]
The conditions refer to the two standing-wave amplitudes at infinity. They are independent of the finite-radius structure of $Q$.

\key{A free wave under four boundary conditions.}
In dimension three choose orthonormal real spherical harmonics $Y_0,Y_1$ of degrees zero and one. Set $x=kr$ and
\[
 f=\frac1r\left[Y_0\sin x+Y_1\left(\cos x-\frac{\sin x}{x}\right)\right].
\]
The radial factors solve the reduced equations of degrees zero and one. Their series at zero give a smooth field. With $\phi=x$, $z=Y_0+\ii Y_1$ satisfies $B(z,z)=0$ and $J(f)=0$.
For a smooth radial cutoff $\chi$ zero near the origin and one on the tail, set
\[
 v=\frac{\chi}{r}(Y_0\cos x-Y_1\sin x).
\]
Then $w=\ii z$, $F_v=O_{L^2}(r^{-2})$ on the tail, and
\[
 J(f+\tau v)=2k\tau+\tau^2 J(v).
\]
Consequently all freely varying traces exclude this wave. Fixing $z$ admits it. Allowing the real line $\R z$ also admits it, even with variable amplitude. Allowing the complex line $\C z$ again excludes it. All four conclusions follow from \eqref{geq4}.

\key{A practical test using phase shifts.} For a radial problem in a finite list of regular channels with trace basis $e^{\ii\delta_j}Y_j$, let
$z=\sum c_j e^{\ii\delta_j}Y_j$ with real $c_j$ and real orthonormal $Y_j$. With fixed leading trace allowed to be chosen, some nonzero solution has finite action exactly when
\[
             0\in\operatorname{conv}\{e^{2\ii\delta_j}:1\le j\le n\}.
\]
Indeed the normalized squares $c_j^2/\sum c_h^2$ are precisely convex weights. Three channels suffice whenever any finite combination works, by planar convexity. A single channel never works. For infinitely many channels and an actual trace \eqref{geq2} the test is the absolutely convergent sum $\sum c_j^2 e^{2\ii\delta_j}=0$.

\key{Fixed quadrature after subtraction.}
Take $z=a+\ii b$, prescribe $a=g$ and vary all $b$. The correction to $\A$ is $-k\langle g,b\rangle$. In the finite radial example every $g$ has a unique trace iff all $\cos\delta_j\ne0$. Then $b_j=g_j\tan\delta_j$. Rotating the reference quadrature avoids the finitely many exceptional angles. In infinitely many diagonal channels with all square-summable coefficients realized, the exact bounded-inversion condition is $\inf_j|\cos\delta_j|>0$.

\section{Sharp bounds for a common radial phase}
Restrict traces to the complex span of $n$ real orthonormal angular functions. This identifies the space with $\C^n$, the quadratic form with $z^Tz$ and $\Om$ with the imaginary part of the Hermitian product. Compatibility concerns all allowed trials, irrespective of the potential inside the ball.

\begin{thm}[Sharp dimension bounds]\label{general4}
Let $n\ge2$, and suppose the phase is common. For the ordinary action the greatest real dimensions of compatible affine and smooth nonlinear trace families, away from zero in the latter case, are respectively
\[
             \boxed{\lfloor n/2\rfloor\quad\text{and}\quad n-1.}
\]
Both bounds persist if one allows a smooth finite trace correction. For the surface-subtracted action the greatest dimension in either class is $n$.
\end{thm}
\begin{proof}
Write $g+L$ for an affine family. By Theorem~\ref{general3} its direction space is isotropic for $\Om$ and satisfies $B(L,L)=0$. The first condition gives $L\cap\ii L=0$ by $\Om(v,\ii v)=\|v\|^2$. Hence the complex span $U=L+\ii L$ has complex dimension $\dim_\R L$. The second condition implies $U\subset U^{\perp_B}$, so $2\dim_\C U\le n$. Equality up to rounding is attained by the real span of
\[
         e_{2j-1}+\ii e_{2j},\qquad 1\le j\le\lfloor n/2\rfloor .
\]
These vectors are pairwise $B$-orthogonal including on the diagonal, and their Hermitian products are real.

At a nonzero point of a smooth family in the cone, $T_zM$ lies in the complex hyperplane $B(z,w)=0$ by differentiation. Isotropy again forces the complex dimension of the span to equal the real tangent dimension. This bounds the latter by $n-1$. For sharpness take
\[
 M=\{(x,\ii|x|):x\in\R^{n-1}\setminus\{0\}\}.
\]
Its square sum vanishes and $\Om(z,dz)=0$ directly. The subtracted case has only the isotropic bound $n$, attained by $\R^n$. A nonlinear example with a correction is $\{x+\ii(x_1^2,\ldots,x_n^2)\}$, where $\alpha=k\sum x_j^2\dd x_j$ is exact.
\end{proof}

\key{Consequence for boundary data.} Suppose the physical traces form an $n$-dimensional real space. A complementary linear variation space must also have dimension $n$. Thus in the common-phase problem no compatible affine family for the ordinary action can supply this complement. This is stronger than failure of one particular choice of perturbations. For $n=1$ the ordinary cone contains only zero.

The surface subtraction changes the domain of definition, even though it leaves all existing finite limits unchanged. Adding a finite function of the trace alone cannot repair a divergent limit.

\key{Classification up to rotation.} In fact every compatible linear $L$ for $J$ has the displayed paired form up to a real orthogonal change of basis. Choose a real orthonormal basis $z_j=a_j+\ii b_j$ of $L$. Its Hermitian Gram matrix is the identity by isotropy. Combining this with $B(z_j,z_h)=0$ makes the $2\dim_\R L$ vectors $\sqrt2\,a_j,\sqrt2\,b_j$ orthonormal in $\R^n$. Without a correction the span of $g$ and $L$ has the same property.

\section{The criterion for a full family}
Use the entire Hilbert space $\HHH$ as a real symplectic space. A closed real subspace is Lagrangian if $L=L^{\Om}$, where the superscript denotes the skew orthogonal complement. Equivalently it is isotropic and $\HHH=L\oplus\ii L$ orthogonally for the real inner product, since $\Om(v,w)=(\ii v,w)_\R$.

Let $\nu=\beta_*\sigma$ be the distribution of the angular coefficient, so that $\int g\dd\nu=\int_S g(\beta)\ds$. For background on Rajchman measures see \cite{lyons}. Call $\nu$ Rajchman if $\widehat\nu(\xi)=\int e^{\ii\xi b}\dd\nu(b)\to0$ as $|\xi|\to\infty$.

\begin{thm}[Fourier decay criterion]\label{general5}
The following statements are equivalent.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item The measure $\nu$ is Rajchman.
\item The ordinary action exists on all of $\X$.
\item Some Lagrangian subspace of traces is contained in $\N$.
\item Some nonempty $C^1$ submanifold of $\N$ has Lagrangian tangent spaces everywhere.
\end{enumerate}
In this case every linear Lagrangian boundary condition is compatible for $J$, and every affine translate is compatible with the correction of Theorem~\ref{general3}.
\end{thm}
\begin{proof}
Assume the first condition. For any $g\in L^1(S)$ the pushforward of $g\ds$ is absolutely continuous with respect to $\nu$. Approximate its integrable density in $L^1(\nu)$ by finite linear combinations of $e^{\ii a b}$ with $a\in\R$, using compact support and Stone--Weierstrass. Each frequency merely translates $\widehat\nu$. Taking $g=z^2$ proves the second condition. Then use $L=L^2(S;\R)$ to obtain the third condition, which implies the fourth.

For the converse put $D=\{z:B_t(z,w)\to0\ \forall w\in\HHH\}$, a closed complex subspace since $|B_t(z,w)|\le\|z\|_2\|w\|_2$. At a point $z$ of the manifold, for any tangent $w$, take a curve $z_\epsilon=z+\epsilon w+o(\epsilon)$ in the manifold. Subtract the two diagonal forms at $z_\epsilon$ and $z$, divide by $2\epsilon$, then take $\limsup_{t\to\infty}$ in absolute value. The uniform bilinear bound gives $\limsup|B_t(z,w)|=o(1)$ as $\epsilon\to0$. Thus $z\perp_\beta w$. Each Lagrangian tangent space $T$ satisfies $T\oplus\ii T=\HHH$. In particular it is infinite dimensional and spans $\HHH$ over $\C$, hence $z\in D$. Now the entire manifold lies in $D$, so its tangents lie there too. It follows that $D=\HHH$. Taking both arguments equal to $1$ gives positive-frequency decay, and conjugation gives the other sign.
\end{proof}

For constant $\beta$, $\nu$ is a point mass and the criterion fails. For $d=3$ and $\beta=b\omega_3$, $b\ne0$, the transform is $4\pi\sin(b\xi)/(b\xi)$ and the criterion holds. In particular the change in admissible boundary dimension can occur for arbitrarily small angular dependence. The limit is taken at fixed $b$.

\key{Mixed angular behaviour.} Suppose the distribution consists of an absolutely continuous part and finitely many atoms at distinct $b_j$, with level sets $E_j=\{\beta=b_j\}$. Then
\[
 z\perp_\beta w\quad\Longleftrightarrow\quad
                    \int_{E_j}zw\ds=0\quad\text{for every }j.
\]
Indeed the absolutely continuous contribution decays by the Riemann--Lebesgue lemma applied to the weighted pushforward. Multiply the remaining finite exponential sum by $e^{-2\ii t b_j}$ and average on $[0,T]$ to isolate each coefficient. Thus even one plateau of positive area prevents a full Lagrangian family.

\section{Prescribing data and constructing an anisotropic state}
\begin{prop}[Solving for every prescribed coset]\label{general6}
Suppose $\Lambda$ is closed. There is a closed isotropic $L$ complementary to $\Lambda$, so that every $g+L$ gives exactly one solution trace by the corrected principle for $\A$, if and only if $\Lambda$ is Lagrangian. For the same statement with $J$ one needs exactly one additional condition, namely that $\nu$ is Rajchman.
\end{prop}
\begin{proof}
If $\HHH=\Lambda\oplus L$ with both summands isotropic, then for $x\in\Lambda^\Om$ its $L$ component pairs to zero with $\Lambda$ and $L$, hence vanishes. The same argument interchanges the summands. Conversely choose $L=\ii\Lambda$. For $J$, already the zero coset must lie in $\N$ for compatibility, so Theorem~\ref{general5} is necessary and sufficient.
\end{proof}
For example, when $\Lambda$ is Lagrangian write $g=g_0+\ii g_1$ with $g_0,g_1\in\Lambda$. For $L=\ii\Lambda$ the selected trace is $g_0$. This abstract complement uses knowledge of the physical space. The fixed-quadrature test in Section~9 avoids that choice.

In particular, if $\Lambda$ is Lagrangian and $\nu$ fails the criterion, some genuine traces have divergent ordinary action. When the criterion holds, the line test with $w=\ii z$ still excludes unrestricted stationarity. Existence of the action and vanishing of the boundary variation are independent requirements.

\key{An exact example with a direction-dependent tail.}
Take $d=3$, $p=k$ and $\beta=b\omega_3$ with $b\ne0$. Choose $R$ so large that $h=k+\beta/r>k/2$ beyond a small collar about $R$. On this exterior take
\[
 \psi=k(r-R)+\beta\log(r/R)+\pi/2,\quad
 f=r^{-1}a\sin\psi,\qquad a(R)=1,
\]
\[
 \partial_r(a^2h)+r^{-2}\operatorname{div}_S(a^2\nabla_S\psi)=0 .
\]
This transport equation has a smooth positive solution. Indeed $m=a^2h$ is transported as a density by $V=\nabla_S\psi/(r^2h)$. Every angular $C^j$ norm of $V$ is $O_j((1+\log r)/r^2)$ and integrable. The flow formula
$m(r,\Phi_r)\det D\Phi_r=m(R,\cdot)$ with surface Jacobian gives uniform positive lower and upper bounds. Differentiating the flow equation and applying Gronwall successively bounds all angular derivatives of the flow and inverse. Hence $m'=-\operatorname{div}_S(mV)$ is integrable in each such norm and $m$ converges smoothly. Since $m'= -\operatorname{div}_S(mV)$, its next derivative is $-\operatorname{div}_S(m'V+mV')$. Here $V'=O_j((1+\log r)/r^3)$ in each angular norm. Applying $a=(m/h)^{1/2}$ yields $a'=O((1+\log r)/r^2)$ and $a''=O((1+\log r)^2/r^3)$.

Define on the exterior
\[
 Q=|\nabla\psi|^2-\frac{\Delta(a/r)}{a/r}
   = k^2+2k\beta/r+O((1+\log^2 r)/r^2).
\]
The transport equation cancels the cosine term in $\LL f$, including through nodes. In the collar $f>0$, so smoothly join $f$ inward to a positive constant and set $Q=-\Delta f/f$ there and inside. This gives a smooth real global example with trace $z=a_\infty e^{\ii(\pi/2-kR-\beta\log R)}\ne0$ for $\phi=kr$. The wave is stationary for $J$ on $M=e^{\ii(\pi/2-kR-\beta\log R)} L^2(S;\R)$ by Theorems~\ref{general3} and~\ref{general5}. This construction chooses $Q$ at one energy. It asserts no inverse result for a preassigned potential.

\section{Does the centre of integration matter?}
Conditionally convergent volume integrals can depend on the exhaustion. For a fixed vector $c$ replace $|x|<R$ by $|x-c|<R$, keeping the original trace convention. Write $J_R^c$ for this integral.

\begin{thm}[Translated balls]\label{general7}
For every $f\in\X$ and every fixed $c$,
\begin{equation}\label{geq6}
 J_R^c(f)=\A(f)+\frac{k}{2}\im\left(e^{2\ii\phi(R)}
       \int_S e^{2\ii k c\cdot\omega}e^{2\ii\beta\log R}z^2\ds\right)+o(1).
\end{equation}
Consequently convergence for every centre in a nonempty open set is equivalent to $z\in D$ from Theorem~\ref{general5}. It then holds for every centre with value $\A(f)$. In the common-phase case even one open set forces $z=0$.
\end{thm}
\begin{proof}
We first show that on each fixed-width shell $|r-R|\le C$,
\[
                 \int_{R-C}^{R+C} r^{-2}\|\nabla_Su\|_2^2\dr=o(1).
\]
Use a smooth nonnegative cutoff $\eta(r-R)$ equal to one there with fixed compact support. By the reduced equation and integration by parts the integral with $\eta$ equals
\[
 \int\eta(k^2\|u\|_2^2-\|u'\|_2^2)\dr
       -\int\eta'\langle u,u'\rangle\dr+o(1).
\]
Here $F,W$ have vanishing tail integrals and the remaining coefficient errors vanish uniformly. On the support replace $u,u'$ in norm by $U=\im(e^{\ii(\theta(R,\omega)+k(r-R))}z)$ and $U'$, with errors $o(1)$ by \eqref{geq2}. Since $U''=-k^2U$, the two integrals cancel.

The translated outer radius on the ray $\omega$ is $R+c\cdot\omega+O_c(1/R)$. In the difference of the two volume integrals the scaled radial integrand on that shell is, up to $o(1)$ in $L^1(\dr\ds)$,
\[
       (U')^2-k^2 U^2=\partial_r(UU').
\]
Indeed the angular part is covered above, the $s/r$ terms vanish, and Cauchy--Schwarz handles products. Integrating to the shifted radius costs only $O_c(\|z\|_2^2/R)$ for the endpoint error. Adding the centred formula gives \eqref{geq6}.

The two shifts from Theorem~\ref{general2} now show that the integral inside \eqref{geq6} tends to zero at each specified centre. The exponentials $e^{2\ii k c\cdot\omega}$ for $c$ in an open set have dense complex span in $L^2(|z|^2\ds)$. Indeed an orthogonal density defines a finite measure on the sphere whose Fourier transform vanishes on an open set, hence everywhere by analyticity, and the measure is zero by Fourier uniqueness. The error in replacing a multiplier by another is at most $\|z\|_2$ times their distance in $L^2(|z|^2\ds)$, uniformly in $R$, by Cauchy--Schwarz. We may therefore use the multiplier $w/z$ on $z\ne0$ and zero elsewhere, for every $w\in\HHH$. This is precisely $z\in D$. Conversely take $w=e^{2\ii k c\cdot\omega}z$ in the definition of $D$. For a common phase $D=0$ by testing $w=\bar z$.
\end{proof}

\section{How many centres detect divergence?}
For common phase the condition at centre $c$ becomes
\[
                       \int_S e^{2\ii k c\cdot\omega}z(\omega)^2\ds=0.
\]
This is a Fourier uniqueness problem for a \emph{square} density. We use the reflection argument for two hyperplanes from the theory of Heisenberg uniqueness pairs \cite{b5}. The restrictions that the density be a square and that it arise from a genuine real solution require separate checks.

\begin{prop}[Free waves in three dimensions]\label{general8}
For two distinct planes of centres through zero, a nonzero smooth trace of a regular real free scattering wave with finite action at every centre of both planes exists exactly when their angle is a rational multiple of $\pi$. One plane already forces every real-analytic trace to vanish. Conversely, every finite collection of centres admits a nonzero smooth free-wave trace with finite action at them all.
\end{prop}
\begin{proof}
For a plane with reflection $\rho$, vanishing there is equivalent to $z^2\circ\rho=-z^2$. Indeed the projected measure on the unit disk must vanish by Fourier uniqueness, and the two hemispheres have equal projection Jacobians. The equator has zero surface measure. If $z$ is real analytic, the identity
$(z\circ\rho-\ii z)(z\circ\rho+\ii z)=0$ forces one factor to vanish identically on the connected sphere. Applying the reflection twice gives $z=-z$. For two planes, $z^2$ is invariant under rotation by twice the angle. Irrationality gives full axial invariance by continuity. Each reflection fixes the common axis pointwise and preserves every circle about it. Thus $z^2\circ\rho=z^2$, contradicting oddness unless $z=0$.

For a rational angle the reflections generate a finite dihedral group $G$ fixing the common axis pointwise. Choose a small open patch in the northern hemisphere relative to this axis whose images under $G$ are disjoint, by taking a point with trivial stabilizer. Place a nonzero real smooth compactly supported bump on the patch and copy it to the image under $g$ with factor $1$ for rotations and $\ii$ for reflections. Extend to the south by $z(-\omega)=\overline{z(\omega)}$, and set it zero elsewhere. Its square has both odd symmetries.

For $m$ specified centres take $m+1$ real smooth bumps $b_j$ on patches disjoint from one another and from all their antipodes. The even densities $b_j^2(\omega)+b_j^2(-\omega)$ have real transforms. A nonzero real linear combination with coefficients $a_j$ kills all $m$ values. On the original patches use $\sqrt{a_j}\,b_j$ with either complex square root, extending by conjugacy as above.

Finally every such smooth $z$ is realized by the real free wave
\[
        f(x)=\frac{k}{4\pi}\int_{\mathbb S^2}e^{\ii k x\cdot\eta}z(\eta)\dd\sigma(\eta).
\]
For $z\equiv1$ this normalization gives $rf=\sin(kr)$. For $x=r\omega$ integrate in $t=\omega\cdot\eta$. The circle average of $z$ is smooth up to both ends, with values $z(\pm\omega)$, by Taylor expansion in local coordinates and cancellation of odd powers. Two integrations by parts and conjugate symmetry give, uniformly,
\[
 rf=\frac{e^{\ii kr}z(\omega)-e^{-\ii kr}z(-\omega)}{2\ii}+O(r^{-1})
   =\im(e^{\ii kr}z(\omega))+O(r^{-1}).
\] Inserting $\ii kt$ gives the derivative expansion. Thus \eqref{geq2} holds and the constructions are actual solutions.
\end{proof}

\section{Scope of the results}
The derivative estimate on page~370 fails independently of how the action is defined. The stationary-point conclusion depends on that choice. For the attractive Coulomb potential, Theorem~\ref{main} excludes every nonzero stationary point of the finite signed action without any trace hypothesis. Under finite change Theorem~\ref{change} instead admits every separated regular wave, and it admits a superposition exactly when the phases align. By Theorem~\ref{align} such superpositions are finite at every coupling. At fixed $b$ a stationary wave under finite change that contains a sufficiently high degree contains no other degree. The proof gives no bound on the number of aligned degrees that is uniform in $b$. We leave that question open.

For the larger class \eqref{geq1}, Theorem~\ref{general2} rules out stationary solutions with nonzero trace when every vanishing variation preserving the domain is allowed. It also determines which solutions survive additional boundary restrictions. The latter result uses \eqref{geq2}. A general plane wave, for instance, lies outside this class.

The surface correction in \eqref{geq3} leaves every existing finite limit unchanged and extends the domain of the action. Kohn's variational principles for scattering data \cite{b2} illustrate the importance of the choice of functional and boundary conditions. Isotropic boundary data and exact one-forms are classical in variational theory \cite{b4}. A related boundary form governs self-adjoint extensions on compact manifolds with boundary \cite{aim}. Here the boundary variables are asymptotic wave amplitudes, and an additional restriction comes from convergence of the original signed integral. Theorem~\ref{general4} quantifies that restriction in finitely many channels, and Theorem~\ref{general5} gives a Fourier criterion in the full trace space.

\subsection*{Historical scope and prior work}
The standard Coulomb expansions already give the ingredients of \eqref{correction}. See \cite[\S14.5]{as} and \cite[\S33.11]{b6}. Galler, Canfield and Freericks \cite[\S3.4]{gcf} reconstruct Schrödinger's continuum calculation through its large-radius asymptotics. We have not located an explicit earlier correction of the derivative inference on page~370. We make no claim of historical priority. The stronger question in Theorem~\ref{main} is whether one can detect nonstationarity while keeping the entire variation line in the domain. For Proposition~\ref{general8} the criterion for general measures on a sphere is already in \cite[Lemma~2.2 and Theorem~4.2]{b5}. The construction here imposes the square-density and real-wave conditions. The prime-factor argument in Theorem~\ref{align} is related to work on squares in products of quadratic values \cite{cilleruelo} and on arctangent sums \cite{amm}. The distinction between fixed and varying lower endpoints matters here. The latter requires control of the interval between two degrees, supplied by \eqref{decrease} together with their separation.

\subsection*{Formal verification and supplementary material}
The Lean~4 supplement is available at \url{https://doi.org/10.5281/zenodo.25732921}. The files in \texttt{formal/} verify the fixed-mode asymptotics with solution-dependent phase and the two-test radial argument of Appendix~A (\texttt{Unrestricted.lean}). The three-dimensional reduction in \texttt{Resolution.lean} is conditional on the spherical expansion and integration identities and uses globally $C^2$ fields. \texttt{Relative.lean} checks the coefficient and subsequence arguments for finite change. \texttt{Count.lean} verifies the exact count in Proposition~\ref{exceptions} for the recursive phase differences. For Theorem~\ref{align}, \texttt{coulomb\_pairs} in \texttt{Align.lean} proves finiteness for the recursive phases assuming $L(N)/(N\log N)$ tends to a positive constant for each irreducible integer polynomial vanishing at $\ii b/2$. The proof includes the construction of the primitive polynomial and the divisibility in \eqref{smooth}. The asymptotic derived from Sah's estimates, the enlarged domain, the full stationarity classification and the density assertion remain outside this formal verification.

\appendix
\section{A second proof of the infinite case by two tests}
Theorem~\ref{align} shows by arithmetic that a nonzero finite-action solution cannot have infinitely many active degrees with all phases equal modulo $\pi$. Here we assume such a solution and derive a contradiction from the radial equation and the resulting gaps between degrees. We assume neither summability nor a bound on the mean radial mass. We test the boundary flux first against the highest degree below a gap and then against one fixed degree. The first test bounds each weight. The second bounds their sum.

\key{Why there are gaps.} As in Section~4, for active $h>j\ge1$, the sum of the arctangents from $j+1$ to $h$ is a positive multiple of $\pi/2$, at most $(b/2)\log(h/j)$. Hence
\begin{equation}\label{gap}
 h/j\ge q:=\exp(\pi/b)>1 .
\end{equation}
Take $S$ infinite and put $x_i=1+\lambda_i$. By \eqref{gap} successive $x_i$ grow by at least a fixed factor $q_0>1$, including a possible first index zero. Write
\[
 U_i=F_i^2,\quad p_i=F_i F_i',\quad d_i=p_i-U_i/r,\quad M(r)=\|rf(r,\cdot)\|_2^2 .
\]
Parseval and \eqref{B} give $M=\sum_{i\in S} w_i U_i$ and $\J_r(f)=\sum_{i\in S}w_i d_i=M'/2-M/r$. The flux series converges absolutely by Cauchy--Schwarz. As $(M/r^2)'=2\J_r(f)/r^2$, bounded action gives $M(r)=O(r^2)$.

\key{An interval between successive degrees.} All indices below are active. Choose $0<\sigma\le1/64$ with $1+32\sigma\le q_0$, and set $(\alpha,\beta,\gamma)=(1+\sigma,1+2\sigma,1+4\sigma)$. For large $N\in S$ put
\[
 L=\sqrt{x_N},\quad I=[\alpha L,\beta L],\quad T=\gamma L,\qquad
 [g]_L=L\int_I g(r)\,\frac{\rd r}{r^2}.
\]
For $i>N$, $Q_i\le-\eta<0$ on $(0,T]$ uniformly, since $\lambda_i\ge q_0 L^2-1$. Thus $U_i''\ge2\eta U_i$ and $U_i'(0)=0$. For $r\in I$, convexity and two integrations give
\[
 0\le 2p_i(r)\le U_i(r+1)-U_i(r),\qquad
 \eta(T-r-1)^2U_i(r+1)\le U_i(T).
\]
Consequently $\sum_{i>N}w_i|d_i(r)|=O(M(T)/L^2)=O(1)$ throughout $I$.

\begin{lem}[Two product estimates]\label{weight}
For $i,j\le N$ one has, uniformly,
\begin{equation}\label{gram}
 [p_i^2]_L\ge c>0,\qquad
 |[p_i p_j]_L|\le\frac{CL}{|\lambda_i-\lambda_j|}\quad(i\ne j).
\end{equation}
\end{lem}
\begin{proof}
For $r\ge\alpha L$ the coefficients $Q_i$ are bounded above and away from zero. The energy $H_i=(F_i')^2+Q_iF_i^2$ tends to one and $H_i'=Q_i'U_i$. In fact
\[
 1-\lambda_i/r^2\le H_i\le 1+b/r .
\]
Indeed, for $A=1-\lambda_i/r^2$ and $B=1+b/r$, both ratios $H_i/A,H_i/B$ tend to one. Direct differentiation gives
\[
 A^2(H_i/A)'=AB'U_i-A'((F_i')^2+bU_i/r)\le0,\qquad
 B^2(H_i/B)'=-B'(F_i')^2+\lambda_i(2+b/r)U_i/r^3\ge0 .
\] Thus $F_i,F_i',p_i,p_i'$ are bounded on $I$. Since $\lambda_i\le L^2$ and $r\asymp L$ there, $e_i=Q_i'U_i=O(1/L)$ uniformly.

The key observation is that the product itself satisfies a second-order equation.
\begin{equation}\label{product}
 p_i''+4Q_i p_i=-e_i,\qquad (p_i')^2+4Q_i p_i^2=H_i^2 .
\end{equation}
Hence $(p_i p_i')'=H_i^2-8Q_i p_i^2-p_i e_i$. The endpoint difference is $O(1)$ and $\int_I|p_i e_i|\dr=O(1)$, whereas $\int_I H_i^2\dr$ is bounded below by a positive constant times $L$. The upper bound on $Q_i$ now gives $\int_I p_i^2\,\rd r\ge c_1L$ for large $L$, proving the first estimate. For the second, subtract the two equations after cross multiplication.
\[
 (p_i'p_j-p_i p_j')'
   =4(\lambda_i-\lambda_j)p_i p_j/r^2+p_i e_j-e_i p_j.
\]
The boundary values and integrated error are bounded. This proves \eqref{gram}.
\end{proof}

\key{First test.} Put $G_{ij}=[p_i p_j]_L$, $W_N=\sum_{j\le N} w_j$. The tail bound and bounded action give $\sum_{j\le N}w_jd_j=O(1)$ on $I$. Replacing $d_j$ by $p_j$ costs $O(1/L)$ per mode. Multiply by $p_i$ and average to get
\begin{equation}\label{rows}
 \left|\sum_{j\le N}w_j G_{ij}\right|\le C(1+W_N/L),\qquad i\le N .
\end{equation}
For $i=N$ all off-diagonal entries are $O(1/L)$ by \eqref{gram} and the gap. Hence $cw_N\le C'(1+W_N/L)$. There are $O(\log L)$ terms. At a record weight, $W_N=O(w_N\log L)$, so the term $O(w_N\log L/L)$ can be absorbed on the left for all large records. The finitely many earlier records also have a finite maximum.

\key{Second test.} Fix $m=\min S$. For $x_j\le L$, Section~2 gives $p_j=p_m+O(x_j/L)$ on $I$, by multiplying the two radial estimates. Indeed $Q_j\ge 1-\alpha^{-2}>0$ and $H_j\le1+b/r$ on $[\alpha L,\infty)$ by Lemma~\ref{weight}. Thus $F_j$ is bounded uniformly there and the integral of $|Z'|$ from $r$ to infinity is $O_b(x_j/L)$. The phases agree modulo $\pi$, so their leading products coincide. For $x_j>L$ use \eqref{gram}. Thus
\[
 G_{mj}\ge c\,1_{\{x_j\le L\}}-C\min\{x_j/L,L/x_j\},\qquad j\le N .
\]
The errors have bounded sum by two geometric series. Now $W_N=O(\log L)$, so \eqref{rows} bounds $\sum_{x_j\le L} w_j$ uniformly. Hence $\sum_j w_j<\infty$.

\key{Contradiction.} Average the action against $h=\sin(2\theta+2\delta_m)$ on $[R,2R]$. The average tends to zero since the action converges. Each $d_i h$ has limiting mean $1/4$ by \eqref{asym}, since $h,h^2$ have means tending to $0,1/2$ by one integration by parts. To pass to the sum, note
\[
 (rH_i)'=(F_i')^2+(1+\lambda_i/r^2)U_i,\qquad 0\le rH_i\le r+b .
\]
Indeed the lower bound follows from the derivative and the value at zero. The upper bound follows from the increasing ratio $H_i/(1+b/r)$. Thus $|d_i h|\le 2(rH_i)'$ for $r\ge1$, so the absolute means are uniformly bounded. In detail, $\sum_i w_i\int_R^{2R}(rH_i)'\dr\le(2R+b)\sum_i w_i$. This permits termwise integration by absolute convergence. Dominated convergence in the resulting series gives $0=\frac14\sum_i w_i$, impossible. This completes the second proof. \hfill$\square$

\key{Bounded radial means.} If $R^{-1}\int_R^{2R}M\,\rd r=O(1)$, finite subsums and the limiting mean $1/2$ of each $U_i$ give summability directly. This includes $f=O(1/r)$.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}